\documentclass[11pt]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Poisson approximation for marked vertices of random disc hulls},
  pdfauthor={Yiheng Fang}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\law}{\mathcal L}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\vertset}{\operatorname{vert}}
\newcommand{\ball}{\overline B}
\newcommand{\sig}{\sigma}

\title{Sharp Poisson approximation for marked vertices\\ of random disc hulls}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The disc hull of $n$ independent uniform points in the unit disc is the
intersection of all radius-$r$ discs containing them. We record the direction of each
sample vertex and its distance from the unit circle multiplied by $n$.
For $\lambda=n(1-1/r)$, consider the zero cell of a stationary isotropic
Poisson line process conditioned on the cell containing the centred disc
of radius $\lambda$. We approximate the vertex process by the outward
edge normals paired with the distances of their lines from the origin
minus $\lambda$.
The total variation distance is of order $(1+\lambda)^{2/3}/n$ uniformly
for $1\le r\le2$. The upper bound follows by comparing insertion thresholds
and integrating out inactive constraints. For the lower bound we identify
triples of Poisson edges for which the two outer marks force the middle
sample point to be redundant in the disc hull.
\end{abstract}


\section{The marked approximation}

Let $X_1,\ldots,X_n$ be independent and uniform with respect to area in the
closed unit disc of $\R^2$. For $1\le r\le2$ define
\[
 H_{n,r}=\bigcap_{\{b:\,\max_i|X_i-b|\le r\}}\ball(b,r),
 \qquad
 \lambda=n(1-1/r),\qquad k=(1+\lambda)^{1/3}.
\]
A vertex is a boundary point admitting more than one supporting line.
We study the finite point process
\[
 V_{n,r}=\sum_{i:\,X_i\in\vertset(H_{n,r})}
       \delta_{(X_i/|X_i|,\,n(1-|X_i|))}
 \quad\text{on } E=S^1\times[0,\infty).
\]
Almost surely all sample points are nonzero. We call the second coordinate
of a mark its depth.

Write $\sig(du)=d\theta/\pi$, with angle measured in radians, and let
$\Pi$ be a Poisson process on $E$ with intensity $\mu(du\,dh)=\sig(du)\,dh$.
For a locally finite configuration $\eta$ put
\[
 Z(\eta)=\bigcap_{(u,h)\in\eta}\{z\in\R^2:z\cdot u\le\lambda+h\},
 \qquad Z_\lambda=Z(\Pi).
\]
Let $W_\lambda$ consist of the atoms of $\Pi$ whose lines contain edges
of $Z_\lambda$, that is, segments of positive length. The cell is almost
surely a bounded polygon, as shown below. We equip counting measures with
the $\sigma$-field generated by counts on Borel sets and use
$\tv(P,Q)=\sup_B|P(B)-Q(B)|$ over measurable events.

\begin{theorem}\label{thm:main}
There are absolute constants $0<c<C<\infty$ and $n_0$ such that for every
$n\ge n_0$ and $1\le r\le2$,
\[
 c\,\frac{(1+\lambda)^{2/3}}{n}
 \le \tv\bigl(\law(V_{n,r}),\law(W_\lambda)\bigr)
 \le C\,\frac{(1+\lambda)^{2/3}}{n}.
\]
\end{theorem}

At $r=1$ the comparison cell is the zero cell of a stationary isotropic
Poisson line process. Indeed, orient each line by its normal pointing
from the origin towards the line and use its distance from the origin
as offset. In these coordinates the line intensity is $d\theta\,dh/\pi$.
Conditioning on no offset below $\lambda$ and subtracting $\lambda$
from the remaining offsets gives a fresh copy of $\Pi$ by independent
increments. Thus $Z_\lambda$ has the law of the zero cell conditioned to
contain $\ball(0,\lambda)$. For $\lambda>0$ this is the Poisson $K$-cell
studied by Hug and Schneider \cite{HugSchneider} with $K=\ball(0,\lambda)$.
Calka and Schreiber \cite{CalkaSchreiber} studied the Crofton cell in the
large inradius regime.

For random disc polygons, Fodor, Kevei and V\'igh \cite{FKV} obtained
expectation asymptotics both at equal radii and for a fixed positive
curvature gap. Fodor, Gr\"unfelder and V\'igh \cite{FGV} proved matching
variance lower bounds in the latter regime. At equal radii, the zero-cell
limit of Marynych and Molchanov \cite{MarynychMolchanov} gives convergence
in distribution and of moments for face counts. In spherical geometry,
Nagy and Th\"ale \cite{NagyThale} study a transition in perimeter deviations
as the common radius approaches that of a hemisphere.

Theorem~\ref{thm:main} compares the joint law of all vertex marks as the
two Euclidean radii separate. The error has order $n^{-1}$ when $\lambda$
stays bounded and order $n^{-1/3}$ for each fixed $r>1$. The upper bound
passes to every measurable statistic of the marks, including their number.
The lower bound uses the relative positions and depths of three marks.

The scale $k$ can be read from the linear inequalities. At a test point
$(\lambda+s)v$, only marks satisfying
$h+(\lambda+s)(1-u\cdot v)<s$ can violate an inequality. Their angular
range has order $\sqrt{s/(\lambda+s)}$, so the intensity of such marks
has order $s\sqrt{s/(\lambda+s)}$. This is of constant order for $s=k$.
We use a local version of this estimate to localize the depths where
the disc and linear insertion tests can disagree. The resulting interval
has expected length at most $Ck^2/n$. We then integrate out the
inactive marks to compare the two sampling laws. For the lower bound,
the same curvature correction produces an interval of middle depths
of length proportional to $k^2/n$ on which the two geometries disagree.

Throughout, $c,C$ denote positive absolute constants that may change from
line to line. We take $n\ge100$, so $k^3\le0.51n$. For the shorter angular
distance $d$ on $S^1$ we use
\begin{equation}\label{eq:cos}
 2d(u,v)^2/\pi^2\le 1-u\cdot v\le d(u,v)^2/2.
\end{equation}

\section{Insertion of a mark}\label{sec:insert}

Let $\eta_n$ be the process of all $n$ sample marks. Polar coordinates
give the common distribution $f_n(h)\,\mu(du\,dh)/n$, where
$f_n(h)=(1-h/n)_+$. For a configuration $\eta$ let $L(\eta)$ retain a mark
if some point satisfying all the other linear inequalities strictly
violates its inequality. For bounded $Z(\eta)$ write
\[
 M_\eta(u)=\max_{z\in Z(\eta)}z\cdot u-\lambda\ge0.
\]
The cell contains $\ball(0,\lambda)$, and an inserted mark $(u,h)$ is
retained precisely when $h<M_\eta(u)$. The strict violation criterion
also defines $L$ for unbounded cells.

Almost surely the origin is strictly interior for either input. For $\Pi$
the least depth is positive since $\mu\{h\le t\}=2t$. Each of eight equal
angular sectors contains a mark of finite depth almost surely. Selecting
one per sector bounds the cell, since every direction is within $\pi/4$
of a selected normal. Only finitely many lines can then meet the resulting
bounded polygon. Absolute continuity on finite strips excludes parallel
lines and triple intersections almost surely. Joining a strict violation
point to the origin gives a point of equality with every other inequality
strict. Conversely, from an interior point of an edge relative to its
line one can move slightly outwards, avoiding the other lines. Local
finiteness on bounded sets justifies both perturbations. In particular
$L(\Pi)=W_\lambda$ almost surely.

\paragraph{Disc constraints.}
Almost surely a sample point $x$ is a vertex if and only if a closed
radius-$r$ disc contains all other points and strictly misses $x$.
Indeed, move the centre of such a disc towards zero until $x$ is on the
circle. All other points are then strictly inside by convexity, since the
disc about zero contains the whole sample strictly. An open arc of centres
on the circle of radius $r$ about $x$ therefore gives distinct supporting
lines at $x$.

Conversely, if $x$ is on the hull boundary, compactness of the admissible
centres gives a containing disc touching $x$. Almost surely there are no
coincidences, no pair at distance $2r$ and no three points on a circle of
radius $r$. For the last assertion, condition on two points, through which
there are at most two such circles. Thus at most one other point is touched.
Its circle in the space of centres crosses the circle about $x$ transversely.
Moving along the latter makes the other constraint strict while preserving
all strict inequalities. A small motion away from $x$ now gives the required
disc. The hull has interior almost surely since it contains the ordinary
convex hull of the sample.

\paragraph{The curvature correction.}
A centre capable of missing a sample point has norm greater than $r-1$.
Parametrize centres and their associated linear test points by
\[
 b=-(r-1+q/n)v,\qquad z=(\lambda+q)v,\qquad q\ge0,\quad v\in S^1.
\]
For $x=(1-h/n)u$ set $a=1-u\cdot v$ and $D=(\lambda+q)a$.
The identity $|x-b|^2=(r+(q-h)/n)^2-2(1-h/n)(r-1+q/n)a$ gives
\begin{equation}\label{eq:expansion}
 \begin{aligned}
 F(u,h;q,v)&=\frac{n}{2r}\bigl(|x-b|^2-r^2\bigr)
      =q-h-D+\frac{\Delta(u,h;q,v)}{n},\\
 \Delta(u,h;q,v)&=\frac{(q-h)^2}{2r}+
             \bigl[\lambda q+(\lambda+q/r)h\bigr]a .
 \end{aligned}
\end{equation}
The linear term is $z\cdot u-\lambda-h$. Since $\Delta\ge0$, containment
implies the linear inequality.

For $q\le h\le n$ containment follows from the triangle inequality.
For $0\le h\le q\le n/100$ we have $\Delta\le q^2/2+2qD$.
If $D\ge2q$, then $F\le1.005q-0.98D\le0$. If $D\le2q$, then
$\Delta\le5q^2$. Consequently for $q\le n/100$ a linear slack of at least
$5q^2/n$ suffices for containment of any sample point.

\section{A coupling on the sample}

For a direction $u$ let $Q_\eta(u)$ be the largest $q\ge0$ for which
some $v\in S^1$ satisfies
\begin{equation}\label{eq:local}
 (\lambda+q)v\in Z(\eta),\qquad
 (\lambda+q)(1-u\cdot v)\le2q .
\end{equation}
For binomial inputs impose also $q\le n$. The choice $q=0$, $v=u$ is
admissible. These maxima exist almost surely by compactness, and are
measurable by maximization on bounded radial intervals, where only
finitely many constraints matter. If $z_*$ maximizes support in direction
$u$, then $z_*\cdot u\ge\lambda$. Hence its radial excess
$|z_*|-\lambda$ satisfies \eqref{eq:local} with its own direction, provided
it is within the cutoff. In particular $M_\Pi(u)\le Q_\Pi(u)$.

\begin{lemma}\label{lem:local}
Let $\eta$ be $\Pi$ or a sample of $n-1$ independent marks with law
$f_n\,d\mu/n$. Uniformly in $u$, for $t\ge1$ and $p>0$,
\[
 \PP\{Q_\eta(u)\ge tk\}\le Ce^{-ct},
 \qquad \E Q_\eta(u)^p\le C_p k^p .
\]
For the binomial input the event
$G=\{Z(\eta)\subseteq\ball(0,\lambda+n/100)\}$ satisfies
$\PP(G^c)\le Ce^{-cn}$.
\end{lemma}

\begin{proof}
Suppose \eqref{eq:local} holds with $s\le q\le2s$, where $s\ge k$
and $s\le n$ in the binomial case. Put $R=\sqrt{s/(\lambda+s)}$.
By \eqref{eq:cos}, $d(u,v)\le\pi\sqrt{2}R$. Cover this range by an
absolute number of deterministic arcs of radius $R/8$. In an arc
containing $v$, every normal $w$ satisfies
\[
 (\lambda+q)(1-v\cdot w)\le(\lambda+2s)R^2/32\le s/16 .
\]
A mark there of depth at most $s/4$ would violate feasibility. The arc
times this depth interval has mass $Rs/(16\pi)$ under $\mu$.
Its void probability is at most $\exp(-cRs)$ for either input, since
$f_n\ge3/4$ on the interval in the binomial case and
$(1-p_0)^{n-1}\le e^{-(n-1)p_0}$ for single-mark probability $p_0$.
Now $\lambda+s\le2k^2s$, so $Rs\ge s/(\sqrt{2}k)$. Summing over the arcs
and over $s=2^jtk$, $j\ge0$, proves the tail estimate. Integration
gives the moments.

If $G$ fails, the segment from zero to a point outside the stated ball
contains a feasible point of radius $\lambda+n/100$. Set $s=n/100$ and
cover the entire circle by arcs of radius $R/8$. Since $R\ge1/\sqrt{51}$,
an absolute number of arcs suffices. The same void estimate gives the
claim.
\end{proof}

\begin{lemma}\label{lem:coupling}
On the common sample, $\PP\{V_{n,r}\ne L(\eta_n)\}\le Ck^2/n$.
\end{lemma}

\begin{proof}
Fix the other $n-1$ marks $\eta$ and an insertion direction $u$. On $G$
write $Q=Q_\eta(u)$, $M=M_\eta(u)$ and $\delta=5Q^2/n$.
A disc containing the other points but missing the inserted point gives
$z\in Z(\eta)$ by \eqref{eq:expansion}, so $q\le n/100$. The bounds in
Section~\ref{sec:insert} imply $h<q$ and $D<2q$. Thus $q\le Q$ and
\begin{equation}\label{eq:necessary}
 h<z\cdot u-\lambda+\delta\le M+\delta .
\end{equation}

For a sufficient condition we move a support maximizer into the cell.
This requires an inscribed disc $\ball(y,\rho)$ whose radius has a
controlled reciprocal. For $\lambda\ge1$ take $y=0$, $\rho=\lambda$.
For $\lambda<1$ let $H_2$ be the second-smallest depth and $u_1$ the normal
of the shallowest mark. Take
\[
 y=-H_2u_1/2,\qquad \rho=\lambda+H_2/2 .
\]
Indeed $y\cdot u_1+\rho=\lambda$ and $y\cdot w+\rho\le\lambda+H_2$ for
every other normal. In both cases $\rho\ge\lambda$, $|y|\le\rho$ and
$\rho>0$ almost surely.

Set $B=\delta(1+(\lambda+Q)/\rho)$ and suppose $0\le h<M-B$.
As $(\delta/\rho)Q\le B<M\le Q$, we have $\delta/\rho<1$.
For a support maximizer $z_*$ in direction $u$ put
\[
 z'=(1-\delta/\rho)z_*+(\delta/\rho)y .
\]
Every old inequality has slack at least $\delta$ at $z'$. Also
$|z_*|\le\lambda+Q$, so $|z'-z_*|\le B$ and
$z'\cdot u\ge\lambda+M-B>\lambda+h$. In particular
$q'=|z'|-\lambda$ lies in $(0,n/100]$ on $G$, and $z'$ satisfies
\eqref{eq:local}. Thus $q'\le Q$. The slack $\delta$ ensures containment
of all the old points in the corresponding disc, while the positive
linear term in \eqref{eq:expansion} ensures strict violation for the new
point.

By \eqref{eq:necessary} and the linear threshold $M$, disagreement is
confined to a depth interval of length at most
\begin{equation}\label{eq:interval}
 B+\delta\le \frac{5Q^2}{n}\left(3+\frac Q\rho\right).
\end{equation}
For $\lambda\ge1$, Lemma~\ref{lem:local} and $k^3/\lambda\le2$ bound its
expectation on $G$ by $Ck^2/n$. For $\lambda<1$, counting pairs gives
$\PP\{H_2\le s\}\le\binom{n-1}{2}(2s/n)^2\le2s^2$ for $0<s\le1$.
Hence $\E H_2^{-3/2}\le C$, and H\"older's inequality gives
\[
 \E[Q^3/\rho]\le
 2(\E Q^9)^{1/3}(\E H_2^{-3/2})^{2/3}\le C
\]
since $k^3<2$. This gives the same estimate for \eqref{eq:interval}.
Finally integrate against $f_n\,d\mu/n$ and sum over the $n$ choices of
the inserted mark. Since $f_n\le1$ and $\sig(S^1)=2$, the cost on $G$
is at most $Ck^2/n$. The exceptional events cost at most $Cne^{-cn}$.
\end{proof}

\section{The law of the active linear constraints}

We use the multivariate Mecke identity. For a nonnegative measurable
function $g$ of $m$ ordered marks and a configuration,
\begin{equation}\label{eq:mecke}
 \E\sum_{(p_1,\ldots,p_m)\in\Pi^m_{\ne}}
 g\left(p_1,\ldots,p_m,\Pi-\sum_{i=1}^m\delta_{p_i}\right)
 =\int_{E^m}\E g(p_1,\ldots,p_m,\Pi)\,d\mu^m .
\end{equation}
Here the sum runs over ordered distinct atoms. To see the identity,
restrict the chosen atoms to a finite strip $h\le T$ of mass $a$ and
condition on the exterior. Given $j$ atoms in the strip, these have
independent locations with law $\mu/a$ there. Multiplying the Poisson
weight $e^{-a}a^j/j!$ by $j!/(j-m)!$ and dividing by $a^m$ gives the
weight for $j-m$ remaining atoms. Sum over $j\ge m$ and let $T$ increase
to infinity by monotone convergence.

Write $m_\Pi=|W_\lambda|$, $S_\Pi=\sum_{(u,h)\in W_\lambda}h$ and
$A_\Pi=\int_{S^1}M_\Pi(u)\,\sig(du)$. We claim that
\begin{equation}\label{eq:moments}
 \E\bigl[m_\Pi^2+S_\Pi+A_\Pi^2\bigr]\le Ck^2 .
\end{equation}
Indeed, by \eqref{eq:mecke} and the insertion criterion,
\[
 \E m_\Pi=\E A_\Pi,\qquad
 \E S_\Pi=\tfrac12\int_{S^1}\E M_\Pi(u)^2\,\sig(du).
\]
If two inserted marks are both active, deleting either leaves a strict
violation point for the other. Thus both depths are below the respective
support excesses of the cell before insertion. Applying \eqref{eq:mecke}
to pairs yields $\E[m_\Pi(m_\Pi-1)]\le\E A_\Pi^2$. The claim follows from
Cauchy--Schwarz, $M_\Pi\le Q_\Pi$ and Lemma~\ref{lem:local}.

\begin{lemma}\label{lem:density}
We have $\tv(\law(L(\eta_n)),\law(W_\lambda))\le Ck^2/n$.
\end{lemma}

\begin{proof}
For a tuple $P=(p_1,\ldots,p_m)$ of distinct marks of positive depth let
$I(P)$ indicate that $Z(P)$ is bounded and every mark in $P$ is active.
When $I(P)=1$, put
\[
 T(P)=\{(u,h)\in E:h<M_P(u)\},\qquad
 A=\mu(T(P)),\qquad A_n=\int_{T(P)} f_n\,d\mu .
\]
Then $0\le A_n\le\min(A,n)$. The set $T(P)$ consists precisely of the
marks that cut the cell. We use symmetric densities relative to
$d\mu^m/m!$ with order forgotten, and set them to zero where $I(P)=0$.

The density of $W_\lambda$ on configurations of size $m$ is
\begin{equation}\label{eq:pois}
 I(P)e^{-A}.
\end{equation}
Indeed the edge half-planes recover the polygon. A ray from the origin
to an exterior point violates an incident edge inequality beyond its exit
point, even if it exits at a vertex. Conversely, when $I(P)=1$, if no other
atom lies in $T(P)$ then every other half-plane contains $Z(P)$. Tangencies
have probability zero since the graph $h=M_P(u)$ is $\mu$-null. Thus
precisely $P$ is active. Formula \eqref{eq:pois} follows from
\eqref{eq:mecke} and the Poisson void probability.

The law of $L(\eta_n)$ dominates the measure with density
\begin{equation}\label{eq:bin}
 I(P)\frac{(n)_m}{n^m}
 \left(\prod_{i=1}^m f_n(h_i)\right)(1-A_n/n)^{n-m}
 \qquad (m\le n),
\end{equation}
where $(n)_m=n!/(n-m)!$, the last factor is one for $m=n$, and the
density is zero for $m>n$. To obtain this measure choose the ordered
indices and require the remaining marks to avoid $T(P)$. Each successful
active set occurs in all $m!$ orders. This computation counts the
bounded cells and leaves the mass of unbounded cells unrestricted.

On $I(P)=1$ let $R$ be the ratio of \eqref{eq:bin} to \eqref{eq:pois}
and $S=\sum_i h_i$. We have
\begin{equation}\label{eq:deficit}
 (1-R)_+\le C(m^2+S+A^2)/n .
\end{equation}
This is immediate for $m>n$ or $A>n/2$. Otherwise, using
$1-\prod_i(1-x_i)\le\sum_i x_i$ for $0\le x_i\le1$, the deficits of the
falling factorial ratio and the product of $f_n$ are at most
$m(m-1)/(2n)$ and $S/n$, respectively. Moreover,
\[
 e^A(1-A_n/n)^{n-m}\ge e^A(1-A/n)^n\ge e^{-A^2/n}
\]
by $\log(1-x)\ge-x-x^2$ for $0\le x\le1/2$. Replacing this factor by
the last lower bound and adding the deficits proves \eqref{eq:deficit}.

For any event, its Poisson probability minus its binomial probability
is at most the integral of $(1-R)_+$ against \eqref{eq:pois}, summed
over all sizes.
Taking complements bounds the reverse difference. Since the active marks
recover the cell, $A=A_\Pi$ under the Poisson law. Now
\eqref{eq:moments} and \eqref{eq:deficit} give the result.
\end{proof}

The coupling inequality, Lemmas~\ref{lem:coupling} and~\ref{lem:density},
and the triangle inequality prove the upper bound in Theorem~\ref{thm:main}.

\section{A triple of edges that separates the laws}

Consider marks $p_j=(u_j,h_j)$, $j\in\{-,0,+\}$. Measure signed angles
from $u_0$ and let $u_-,u_+$ have angles $-\alpha,\beta$, respectively.
Require
\begin{equation}\label{eq:outer}
 0.20/k\le\alpha,\beta\le0.22/k,\qquad
 k\le h_-,h_+\le1.001k .
\end{equation}
Set
\[
 w_-=\frac{\sin\beta}{\sin(\alpha+\beta)},\qquad
 w_+=\frac{\sin\alpha}{\sin(\alpha+\beta)},\qquad S=w_-+w_+ .
\]
Then $w_-u_-+w_+u_+=u_0$. At the intersection of the two outer lines the
projection onto $u_0$ equals $\lambda+m$, where
\[
 m=w_-h_-+w_+h_++\lambda(S-1).
\]
Thus the middle line cuts off the intersection precisely when $h_0<m$.
We choose the middle depth just below this threshold, requiring
\begin{equation}\label{eq:middle}
 m-\varepsilon<h_0<m,\qquad \varepsilon=10^{-5}k^2/n .
\end{equation}
Write $\mathcal B$ for the event that the observed configuration contains
an ordered triple satisfying \eqref{eq:outer} and \eqref{eq:middle}.
It is measurable by counting triples satisfying these Borel conditions.

We record the numerical margins used below. All decimals denote exact
rationals. The elementary sine and cosine bounds
$x-x^3/6\le\sin x\le x$ and $\cos x\ge1-x^2/2$ for the angles in
\eqref{eq:outer} and their halves give
\[
 \frac{0.019}{k^2}\le
 S-1=\frac{2\sin(\alpha/2)\sin(\beta/2)}{\cos((\alpha+\beta)/2)}
 \le\frac{0.026}{k^2}.
\]
Since $\lambda=k^3-1$ and $\max_{k\ge1}(k-1)/k^3=4/27$, we have
$k^3\le k+\lambda\le1.001k+\lambda\le1.15k^3$. Substitution in
\[
 k+(S-1)(k+\lambda)\le m
 \le1.001k+(S-1)(1.001k+\lambda)
\]
yields $1.019k\le m\le1.032k$. As $\varepsilon\le10^{-5}k$,
\begin{equation}\label{eq:gaps}
 k\le h_0\le1.032k,\qquad
 0.017k\le h_0-h_i\le0.032k\quad (i\in\{-,+\}).
\end{equation}
All three depths are less than $n$.

\begin{lemma}\label{lem:forbidden}
For any such triple put $x_j=(1-h_j/n)u_j$. Every closed radius-$r$
disc containing $x_-$ and $x_+$ contains $x_0$.
\end{lemma}

\begin{proof}
Suppose a disc with centre $b=-(r-1+q/n)v$ contains the outer points and
misses $x_0$. Necessarily $q>h_0$. Let $\theta\in[-\pi,\pi]$ be the
angle of $v$ from $u_0$ and put $\rho_j=1-h_j/n$.

First we show that $-\alpha/2<\theta<\beta/2$. If $\theta\ge\beta/2$,
take $(i,\gamma,\phi)=(+,\beta,\theta)$. If $\theta\le-\alpha/2$,
take $(i,\gamma,\phi)=(-,\alpha,-\theta)$. In either case
\[
 (x_i-x_0)\cdot v
 =\rho_i\cos(\phi-\gamma)-\rho_0\cos\phi .
\]
For $\gamma/2\le\phi\le\pi/2$ this is nonnegative, since
$\cos(\phi-\gamma)\ge\cos\phi\ge0$ and $\rho_i>\rho_0$.
For $\pi/2\le\phi\le\pi$ write the same quantity as
\[
 (\rho_i\cos\gamma-\rho_0)\cos\phi+\rho_i\sin\gamma\sin\phi .
\]
This too is nonnegative. Indeed $\rho_i\ge0.96$ for $n\ge100$ and
$1-\cos\gamma=2\sin^2(\gamma/2)\ge0.019/k^2$, so \eqref{eq:gaps} gives
\[
 \rho_0-\rho_i\cos\gamma
 =\rho_i(1-\cos\gamma)-(h_0-h_i)/n
 \ge\frac{0.96\cdot0.019-0.032\cdot0.51}{k^2}>0 .
\]
In both ranges $|x_i-b|^2>|x_0-b|^2$, since $\rho_i^2>\rho_0^2$.
This contradicts containment of $x_i$ and proves the angular restriction.

Write $a_j=1-u_j\cdot v$ and abbreviate the quantities in
\eqref{eq:expansion} by $F_j,\Delta_j$.
We have $a_0\le0.11^2/(2k^2)<S-1$. With sums over $i\in\{-,+\}$,
\[
 \sum_i w_i a_i=a_0+S-1,\qquad
 \sum_i w_i h_i a_i\ge k(a_0+S-1)\ge h_0a_0 .
\]
Thus the angular terms in $\sum_i w_i\Delta_i$ dominate the angular term in
$\Delta_0$. Since $q>h_0$, each $(q-h_i)^2$ exceeds $(q-h_0)^2$ by at least
$(0.017k)^2$. Using $S\ge1$ and $r\le2$ gives
\[
 \sum_i w_i\Delta_i-\Delta_0\ge \frac{(0.017k)^2}{2r}
 \ge \frac{0.017^2}{4}k^2 .
\]
The identity $\sum_iw_i u_i=u_0$ cancels the terms involving $z$ in the
linear part of \eqref{eq:expansion}. Hence
\[
 F_0-\sum_iw_iF_i
 =m-h_0-\frac{\sum_iw_i\Delta_i-\Delta_0}{n}
 <\varepsilon-\frac{0.017^2 k^2}{4n}<0 .
\]
This contradicts $F_0>0$ and $F_-,F_+\le0$.
\end{proof}

By the disc insertion criterion and Lemma~\ref{lem:forbidden},
\begin{equation}\label{eq:zero}
 \PP\{V_{n,r}\in\mathcal B\}=0 .
\end{equation}

\begin{lemma}\label{lem:occurrence}
We have $\PP\{W_\lambda\in\mathcal B\}\ge c k^2/n$.
\end{lemma}

\begin{proof}
For a reference direction $\xi\in S^1$ define
\[
 D_\xi=\{(u,h):d(u,\xi)\le6/k,\ 0\le h\le3k\}.
\]
This includes all directions if $6/k\ge\pi$, and $\mu(D_\xi)\le36/\pi$.
Let $J_\xi$ require exactly three atoms of $\Pi$ in $D_\xi$, one in each
of the signed angular intervals about $\xi$
\[
 k^{-1}[-0.214,-0.206],\qquad
 k^{-1}[-0.002,0.002],\qquad
 k^{-1}[0.206,0.214],
\]
in order $-,0,+$. Require also $h_\pm\in[k,1.001k]$ and
\eqref{eq:middle} for the actual angles and outer depths. The gaps satisfy
\eqref{eq:outer}, and all allowed depths lie in $[0,3k]$.

We show that on $J_\xi$ all three lines carry edges regardless of the
exterior configuration. Use coordinates $z=(x,t)$ with first axis $u_0$
and second axis its positive quarter turn. On the middle line
$x=\lambda+h_0$ the two outer inequalities reduce to
\[
 t\ge t_-=\frac{x\cos\alpha-\lambda-h_-}{\sin\alpha},
 \qquad
 t\le t_+=\frac{\lambda+h_+-x\cos\beta}{\sin\beta}.
\]
The weighted sum of their slacks is $m-h_0>0$. At $t=t_-$ the plus
inequality is strict, so $t_-<t_+$. At $t=t_+$ the minus inequality is
strict. By \eqref{eq:gaps},
$k^3\le x\le k^3+(k-1)+0.032k\le1.19k^3$.
Each numerator has absolute value at most
\[
 0.032k+1.19k^3(0.22/k)^2/2<0.061k .
\]
Both sines exceed $0.19/k$. On the whole segment $t_-\le t\le t_+$
we therefore have $|t|\le k^2$ and
\[
 k^3\le |z|\le x+t^2/(2x)\le\lambda+2k,\qquad
 d(z/|z|,u_0)\le |t|/x\le1/k .
\]

An exterior mark of depth greater than $3k$ has slack at least $k$.
Any other exterior mark has normal $w$ at distance greater than $6/k$
from $\xi$, hence greater than $4/k$ from $z/|z|$. By \eqref{eq:cos},
\[
 |z|-z\cdot w\ge k^3\,2(4/k)^2/\pi^2>3k ,
\]
again giving slack at least $k$. The segment is therefore a middle edge.
At each endpoint only the middle and the incident outer line bind.
Moving along that outer line into $x<\lambda+h_0$ is possible since its
sine is nonzero. The opposite outer constraint stays strict for a short
distance, and the uniform slack and unit normals keep every exterior
constraint strict. Thus both outer lines also carry edges, proving
$J_\xi\subseteq\{W_\lambda\in\mathcal B\}$ almost surely.

For every choice of angles and outer depths the available middle depth
interval has length $\varepsilon$. The disjoint angular intervals specify
the ordering, cancelling the factorial in the probability of three atoms.
Consequently
\[
 \PP(J_\xi)=e^{-\mu(D_\xi)}
 \left(\frac{0.008\cdot0.001}{\pi}\right)^2
 \frac{0.004\,\varepsilon}{\pi k}\ge c_0\,\frac{k}{n}
\]
for an absolute $c_0>0$. Take $N=\max(1,\lfloor 2\pi k/12\rfloor)$
equally spaced directions. Then $c_1 k\le N\le C_1 k$ for absolute
positive constants. For $N\ge2$ the regions $D_\xi$ have disjoint
interiors and null boundary overlaps, so their events are independent.
Including $N=1$ we obtain
\[
 \PP\{W_\lambda\in\mathcal B\}
 \ge1-\exp(-c_0Nk/n)\ge c\,k^2/n .
\]
The last step uses $k^2/n\le(0.51n)^{2/3}/n$ and
$1-e^{-x}\ge x/2$ for $0\le x\le1$.
\end{proof}

Taking $\mathcal B$ in the definition of total variation,
\eqref{eq:zero} and Lemma~\ref{lem:occurrence} give the lower bound.
This completes the proof of Theorem~\ref{thm:main}.

\bibliographystyle{abbrv}
\bibliography{refs}
\end{document}